\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Irreducibility of Automorphic Galois Representations over Totally Real and CM Fields},pdfauthor={Sayed Barez},
 pdfsubject={The irreducibility conjecture for regular algebraic cuspidal representations},
 pdfkeywords={Galois representations, irreducibility, Frobenius traces, Rankin-Selberg products}}
\newtheorem{theorem}{Theorem}

\numberwithin{equation}{section}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\E}{\mathbb E}
\newcommand{\cO}{\mathcal O}

\newcommand{\cD}{\mathcal D}

\newcommand{\cL}{\mathcal L}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\tp}{\mathsf t}

\newcommand{\mean}{\mathfrak m}
\newcommand{\normg}[1]{\|#1\|_{\mathrm{gr}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Frob}{Frob}

\allowdisplaybreaks[1]
\title{\LARGE Irreducibility of Automorphic Galois Representations\\[3pt]over Totally Real
and CM Fields}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove the irreducibility conjecture for Galois representations attached to regular algebraic cuspidal automorphic representations of $\mathrm{GL}_n$ over totally real and CM fields. The result holds in every rank and at every coefficient prime, without a polarization hypothesis. We compare the dimension of the Galois endomorphism algebra with the simple pole of the Rankin--Selberg self-product. A positive convolution kernel and the prime diagrams of synthetic arithmetic cohomology give an inequality uniform in a cutoff on Frobenius traces. Logarithmic averaging forces the endomorphism algebra to consist of scalars. A second averaging gives a trace moment of order strictly greater than two. For each fixed pair of cuspidal representations we deduce a common zero-free half-plane for all finite-image Galois twists of the incomplete Rankin--Selberg product.
\end{abstract}

\section{Introduction}

Cuspidality on $\GL_n$ is expected to correspond to irreducibility on the Galois side of the
Langlands correspondence. We prove this implication in the regular algebraic case over
totally real and CM fields.

\begin{theorem}[Irreducibility]\label{thm:irred}
Let $F$ be a totally real or CM number field, let $n\ge1$, and let $P$ be a regular algebraic
cuspidal automorphic representation of $\GL_n(\A_F)$. For every rational prime $\ell$ and
every isomorphism $\iota:\overline{\Q}_\ell\xrightarrow{\sim}\C$, the attached representation
\[
       r_{P,\iota}\colon G_F\longrightarrow\GL_n(\overline{\Q}_\ell)
\]
is absolutely irreducible.
\end{theorem}

Here $G_F=\Gal(\overline F/F)$. Theorem~\ref{thm:irred} settles the irreducibility conjecture
in this setting, including $\ell=2$. The assertion is in characteristic zero. There is no
hypothesis of polarization, essential self-duality or additional separation of the
Hodge--Tate weights.

\subsection{The two multiplicities}

Fix $\ell$ and $\iota$, and put $V=r_{P,\iota}^{\vee}$. Our starting point is the integer
\begin{equation}\label{eq:mult}
       m=\dim_{\overline{\Q}_\ell}\End_{G_F}(V).
\end{equation}
Write $V=\bigoplus_{i=1}^t V_i^{\oplus e_i}$ with the $V_i$ absolutely irreducible and
pairwise nonisomorphic. Since the attachment is semisimple, Schur's lemma gives $m=\sum_i
e_i^2$. A proper decomposition contributes at least two. Thus the entire question is whether
$m=1$.

On the automorphic side, let $\pi$ be the unitary normalization of $P$. Cuspidality gives a
simple pole of the Rankin--Selberg self-product $L^S(s,\pi\times\pi^\vee)$ at $s=1$. At each
good finite place $v$ write $q_v=Nv$ and let $A_v$ be the Satake matrix of $\pi_v$. The two
multiplicities meet in the identity
\[
   \tr\big(\Frob_v\mid\End(V)\big)
     =\tr(A_v)\tr(A_v^{-1})=|\tr A_v|^2
\]
in the chosen complex realization. The arithmetic normalization cancels on endomorphisms. The
right side is the first local coefficient of the self-product.

The difficulty is to pass from this identity to a comparison of multiplicities. Removing the
$m$ trivial constituents on the Galois side leaves a trace of variable sign. The simple pole
controls a positive sum that also contains higher prime powers. To compare the two sides we
keep these additional terms as a positive measure and truncate only the first coefficients.
The resulting estimate bounds the excess $m-1$ by an error with bounded integral in the
variable $\log T$, where $T$ is the truncation level. The available interval in $\log T$ has
unbounded length. This forces $m=1$.

\subsection{Relation to earlier work}

The quantifier on $\ell$ is important in the irreducibility conjecture. For a discussion of
the different density statements see Feng and Whitmore \cite[\S1.1]{FW}. Their Theorem~1.1
gives irreducibility at a set of primes of Dirichlet density one for polarized
representations in infinitely many ranks. Over totally real fields, B\"ockle and Hui
\cite[Theorem~1.2]{BH} prove irreducibility at every prime in rank three, and Shavali
\cite[Theorem~A]{Sh} treats rank four outside the essentially self-dual case.

Our argument fixes the member of the compatible system at the outset. It uses arithmetic
information about the full endomorphism representation. In particular, it does not require
compatible systems for the individual $V_i$, or a common field of coefficients for their
separate Frobenius traces. The constants in the comparison can depend on the chosen member.

\subsection{Frobenius trace moments and finite twists}

For a rational prime $p$ outside a fixed finite set put
\[
             B_p=\sum_{q_v=p}|\tr A_v|^2,\qquad \mu_p=\frac{\log p}{p}.
\]
An empty sum is zero. Write $\sum_{\rm res}$ for the sum over good pairs $(v,j)$ with $j\ge1$
for which $j\ge2$ or $q_v$ is not a rational prime.

\begin{theorem}[Trace moments]\label{thm:moment}
For $P$ as in Theorem~\ref{thm:irred} there exist $\eps,\beta>0$ such that
\begin{align}
 \sup_{X\ge2}\sum_{X\le p\le 2X} B_p^{1+\eps}\mu_p&<\infty,\label{eq:moment}\\
 \sum_{\rm res}|\tr(A_v^j)|^2(\log q_v)\,q_v^{-j(1-\beta)}&<\infty.
                                                  \label{eq:residual}
\end{align}
\end{theorem}

Logarithmic averaging suffices for Theorem~\ref{thm:irred}. Weighting the same inequality by
a small positive power of the cutoff gives Theorem~\ref{thm:moment}. In particular
\eqref{eq:moment} bounds a moment of order $2+2\eps$ of each degree-one trace. The estimate
\eqref{eq:residual} gives a power saving on the complementary terms in the logarithmic derivative.

The two theorems have a joint application to a fixed pair of cuspidal representations. For
every finite-image representation $\tau$ of $G_F$ we obtain
\[
      L^S(s,\pi_1\times\pi_2^\vee\otimes\tau)
        =\zeta_F^S(s)^{m_\tau}\exp H_\tau^S(s),\qquad \Re s>1-\eta ,
\]
where $H_\tau^S$ is holomorphic and one $\eta>0$ works for every $\tau$.
Theorem~\ref{thm:irred} identifies the possible cyclotomic constituents through their
determinants. Theorem~\ref{thm:moment} makes the width independent of the twist.
Theorems~\ref{thm:pair} and~\ref{thm:ext} give the precise statements, including the
uniformity over finite extensions.

\subsection{Organization of the proof}

Section~\ref{sec:arithmetic} constructs the trace obtained by removing the full invariant
space. Section~\ref{sec:kernel} smooths the two logarithmic derivatives with one positive
kernel. Section~\ref{sec:cutoff} states the uniform cutoff inequality and deduces
Theorems~\ref{thm:irred} and~\ref{thm:moment} by two integrations.

Sections~\ref{sec:diagram}--\ref{sec:apply} prove the cutoff inequality using the prime
diagrams, Gaussian flags and transport of \cite[\S\S4--8]{VII} in the framework of \cite{II}.
The proof keeps the number of omitted digits fixed as the precision increases. It then
interpolates flags by joins over faces and localizes their variance to a bounded interval of
levels. This last step keeps the error for each prime independent of the total precision.

Section~\ref{sec:mean} proves a mean estimate in which the saving depends only on the moment
exponent. Section~\ref{sec:end} applies it to twisted products. The proofs of
Theorems~\ref{thm:irred} and~\ref{thm:moment} are complete by the end of Section~\ref{sec:apply}.

\section{The trace of the endomorphism representation}\label{sec:arithmetic}

We convert the integer $m$ of \eqref{eq:mult} into the coefficient of a cyclotomic character.
Throughout this section $\Frob_v$ denotes arithmetic Frobenius, and the cyclotomic character
$\chi$ takes the value $q_v$ on $\Frob_v$ away from $\ell$.

\subsection{Normalizations and integrality}
Write $P=\pi|\det|^t$ on $\GL_n(\A_F)$, with $t$ real and $\pi$ unitary. In the normalization
of \cite[Theorem~2.3.2]{ACC}, the geometric Frobenius roots of $r_{P,\iota}$ at good places
are $q_v^{w_P/2}\alpha_{v,i}$, where $w_P=n-1-2t\in\Z$ and $\alpha_{v,i}$ are the Satake
roots of $\pi_v$. These are the arithmetic roots on $V=r_{P,\iota}^\vee$. The polynomials are
over one number field. Their conjugates come from the conjugate cohomological cusps with the
same shift by \cite[Theorem~3.13 and Lemmas~4.9--4.10]{Clozel}. At every such embedding the
bound of Luo, Rudnick and Sarnak \cite[\S1]{BB} gives
\begin{equation}\label{eq:lrs}
 q_v^{-\vartheta_n}\le|\alpha_{v,i}|\le q_v^{\vartheta_n},
                 \qquad \vartheta_n=\tfrac12-\frac1{n^2+1}.
\end{equation}
All the good roots and inverse roots therefore have polynomial bounds.

Over a CM field use \cite[Theorem~1.2.1 and Corollary~1.2.2]{AHTW} at the coefficient
characteristic. The labelled Hodge--Tate numbers are distinct and drawn from a fixed finite
list. At a spherical place finite Weil inertia is trivial and monodromy is zero, since the
comparison bounds it by the zero monodromy of the spherical parameter. Thus the local
representation is crystalline. For a totally real field the local assertion can be tested
after quadratic CM extension split at the finitely many places in question and ramified at an
additional good place. The auxiliary character is ramified there, excluding a self-twist by
inertia. Prime cyclic base change \cite[Chapter~III]{AC} is therefore cuspidal and remains
regular algebraic. Restriction agrees with the new attachment by comparison at good places
and Chebotarev. Restriction to a finite-index subgroup preserves semisimplicity in
characteristic zero. This argument allows the auxiliary field to vary with the coefficient
characteristic.

A fixed integral twist makes the good roots of $V$ and of its dual integral, allowing
separate twists for each. Away from the residue characteristic use a stable lattice at each
coefficient place. At the residue characteristic use the crystalline comparison at all
embeddings. In the convention in which $\chi^{-1}$ has Hodge number one and geometric
eigenvalue $q_v$, twist the geometric representation to place all Hodge numbers in the
nonnegative range. A negative Newton slope would give a negative Newton number on the
negative-slope subobject, with nonnegative induced Hodge number, contradicting weak
admissibility. Thus multiplication by a single fixed power of $q_v$ suffices. Omit the
finitely many rational primes ramified in the base. The same conclusion holds for fixed
products of roots and inverse roots.

Use a finite local field of definition for the semisimple realization, enlarging the global
coefficient field if necessary \cite[Lemma~5.3.1]{BLGGT}. Equivalently a finite extension of
a completion can be placed in the completion of an enlarged number field by approximating a
primitive polynomial and applying Krasner's lemma. All these assertions concern the full
representation.

\subsection{Removing all invariants}

We call a function $c$ an integral coefficient if it is a conjugacy-invariant matrix
coefficient of a continuous finite-dimensional representation of $G_{\Q}$ over a completion
$E_\lambda$ of a number field, unramified off a fixed finite set, and its good Frobenius
values belong to $\cO_E$. We require polynomial bounds at all archimedean embeddings. The
span of the translates is taken in characteristic zero. A nonzero algebraic multiplier can be
included in $c$.

\begin{prop}\label{prop:endo}
For the data of Theorem~\ref{thm:irred}, there is an integral coefficient $c$ on $G_\Q$ whose
translation space contains no $\chi^e$ for $e\in\Z_{\ge0}$ and whose good values at the
chosen complex embedding satisfy
\begin{equation}\label{eq:trace}
          c(\Frob_p)=\lambda_0 p^w(B_p-m),\qquad
          w\in\Z_{\ge0},\quad \lambda_0\ne0 .
\end{equation}
Here $m$ is the endomorphism dimension for the chosen $\ell,\iota$. The coefficient may
vanish identically.
\end{prop}
\begin{proof}
Choose $w\ge0$ so that the good polynomials of $\End(V)\otimes\chi^w$ are integral, and form
\[
     \mathcal R=\Ind_{G_F}^{G_\Q}\big(\End(V)\otimes\chi^w\big).
\]
The Zariski closure of the action on $V$ is reductive by semisimplicity. Thus its action on
$\End(V)$ is semisimple. After restricting the induction to a finite-index normal core we
obtain a direct sum of conjugates of semisimple representations. Averaging a splitting over
the finite quotient proves semisimplicity of $\mathcal R$.

Omit the rational primes below the exceptional places and the primes ramified in $F$. If
$f_v$ denotes residue degree, the monic Frobenius polynomial at $p$ is
\[
 \det(T-\Frob_p\mid\mathcal R)
    =\prod_{v\mid p}
       \det\big(T^{f_v}-\Frob_v\mid\End(V)\otimes\chi^w\big).
\]
Indeed Frobenius acts on the inducing cosets in cycles of length $f_v$ and its return map on
a block is the indicated local action. The polynomial has integral coefficients in a fixed
number field and its conjugate roots have polynomial growth.

Frobenius reciprocity gives, for every integer $e$,
\begin{equation}\label{eq:reciprocity}
 \Hom_{G_\Q}(\chi^e,\mathcal R)
     \simeq \Hom_{G_F}(\chi^{e-w},\End(V)).
\end{equation}
Every good Frobenius root of $\End(V)$ has modulus strictly between $q_v^{-1}$ and $q_v$ by
\eqref{eq:lrs}. Thus the right side of \eqref{eq:reciprocity} vanishes unless $e=w$, when it
has dimension $m$. Write
\[
               \mathcal R=(\chi^w)^{\oplus m}\oplus\mathcal R_0.
\]
The span of the translates of $\tr\mathcal R_0$ is a subquotient of a direct sum of copies of
$\mathcal R_0$ for the action by right translation $f(g)\mapsto f(gh)$. Indeed such
translates are matrix coefficients obtained by varying the vector evaluated in each summand
of the trace. Hence this span contains no cyclotomic power.

Only cycles of length one contribute to the trace at $p$. Consequently
\begin{align*}
 \tr\mathcal R_0(\Frob_p)
   &= p^w\left(\sum_{q_v=p}\tr(\Frob_v\mid\End(V))-m\right)\\
   &= p^w\left(\sum_{q_v=p}|\tr A_v|^2-m\right).
\end{align*}
This proves \eqref{eq:trace} with $\lambda_0=1$. We retain the scalar in the notation to
allow the integral rescaling in Section~\ref{sec:diagram}.
\end{proof}

The integer $m$ is determined before any analytic estimate is applied. In particular,
removing only the scalar line from $\End(V)$ would leave $m-1$ invariant dimensions and would
not give the cyclotomic exclusion needed below.

\section{A positive kernel for two poles}\label{sec:kernel}

\begin{lemma}\label{lem:kernel}
Let $\nu_1,\ldots,\nu_r$ be positive locally finite measures on $[0,\infty)$ with absolutely
convergent Laplace transforms
\[
              \int e^{-su}\,d\nu_j(u)=-F_j'(1+s)/F_j(1+s)
                              \qquad(\Re s>0).
\]
Let $F_j(1+s)$ be real on the positive ray, with a simple pole of positive residue $a_j$ at
$s=0$ and holomorphic elsewhere in a strip $|\Re s|<a$. On closed substrips let $sF_j(1+s)$
have growth $O(\exp(C(1+|\Im s|)^D))$ for a fixed finite $D$. There is a positive smooth
probability density $W$ and a $\delta_0>0$ such that
\begin{equation}\label{eq:kernel}
 \begin{aligned}
 W(t)&\asymp e^{-\delta_0|t|},\qquad |W^{(k)}(t)|\ll_k W(t),\\
 \int W(u-x)\,d\nu_j(u)&=1+O(e^{-\delta_0 x/2})\qquad(x\ge0).
 \end{aligned}
\end{equation}
Every fixed positive-order derivative in $x$ of the last integral is $O_k(e^{-\delta_0 x/2})$.
\end{lemma}
\begin{proof}
Use the bilateral transform $\cL W(s)=\int_{\R}W(t)e^{st}\,dt$. Choose $0<a_0<a$ and an
integer $M$ with $2M>D$. Let $K$ be the inverse transform of
\[
        H(s)=\exp\bigl((-1)^{M+1}s^{2M}\bigr)
                      \prod_{j=1}^r \frac{sF_j(1+s)}{a_j}.
\]
On each closed substrip the exponential gives rapid decay in the imaginary direction. By real
symmetry $K$ is real, and shifting to the lines $\Re s=\pm a_0$ gives $|K^{(k)}(t)|\ll_k
e^{-a_0|t|}$. Also $\int K=H(0)=1$.

Put $P_\delta(t)=(\delta/2)e^{-\delta|t|}$ and $W=P_\delta*K$. For $0<\delta<a_0/2$ sufficiently small,
\[
       \left|\frac{W(t)}{P_\delta(t)}-1\right|
          \le\int |K(y)|(e^{\delta|y|}-1)\,dy<1/2 .
\]
Thus $W$ is positive with the desired two-sided bound. Differentiating the $K$ factor gives
derivative domination. Inversion on $0<\Re s<\delta$ expresses the smoothed integral as the
vertical integral, with factor $1/(2\pi i)$, of
\[
              e^{sx}\frac{\delta^2H(s)}{\delta^2-s^2}
                         \left(-\frac{F'_j(1+s)}{F_j(1+s)}\right).
\]
The included factor $sF_j(1+s)$ cancels the singularity at each zero, with any multiplicity.
At zero the residue is one. Move the contour to $\Re s=-\delta/2$, using Cauchy's derivative
bound on a slightly larger substrip for the pole-removed factors. A positive number of
$x$-derivatives inserts a power of $s$ and removes the residue. This proves \eqref{eq:kernel}
with $\delta_0=\delta$.
\end{proof}

\subsection{The two positive measures}

Use the incomplete Rankin--Selberg self-product $L^S(s,\pi\times\pi^\vee)$ and rational zeta with the
same rational primes omitted. Their negative logarithmic derivatives at $1+s$ correspond to
\[
 d\nu=\sum_{v,j\ge1}|\tr(A_v^j)|^2\frac{\log q_v}{q_v^j}\delta_{j\log q_v},
 \qquad d\nu_0=\sum_{p,j\ge1}\frac{\log p}{p^j}\delta_{j\log p}.
\]
Unitarity identifies the inverse Satake multiset with the complex conjugate multiset, giving
the first positive measure at every power.

The analytic conditions of Lemma~\ref{lem:kernel} follow from the simple pole and finite
order of the completed self-product \cite[Theorem~9.2]{Cog}, \cite[\S1]{Br}. A common
imaginary norm twist on $\pi$ leaves the self-product unchanged. Its only pole near the line
$\Re s=1$ is the simple pole at one. The local unitary generic bounds give finite nonzero
local factors at one, including the archimedean factors. Removing them preserves the pole,
and Stirling's formula gives the required growth. The initial positive series for the
logarithmic derivative converges on $\Re s>1$ in the original variable. Indeed at any larger
abscissa of convergence Landau's theorem would give a real singularity. A real zero there
would give negative residue for the negative logarithmic derivative, contradicting positivity
on approach from the right. The residue of the incomplete function at one is positive by its
Euler product on the real ray.

Fix the resulting $W$ for both measures and write $x=\log X$. The mass of each measure on any
interval of length two is bounded by positivity and \eqref{eq:kernel}. The terms $j\ge2$ of
$\nu_0$ have a finite exponential moment of each order less than $1/2$. Define
\[
 d\sigma=d\nu-\sum_p B_p\mu_p\delta_{\log p},\qquad
 \Sigma(x)=\int W(u-x)\,d\sigma(u),\qquad
 P_x=\sum_p W(\log p-x)\mu_p\delta_{B_p}.
\]
The measure $\sigma$ is positive. By the two kernel identities and the exponential moment of
the higher powers in $\nu_0$, there exists $c_1>0$ such that
\begin{equation}\label{eq:mass}
       \int dP_x=1+O(X^{-c_1}),\qquad
       \int a\,dP_x(a)+\Sigma(x)=1+O(X^{-c_1}).
\end{equation}
In particular the mass and first moment of $P_x$ are bounded uniformly in $x\ge1$. The
nonnegative quantity $\Sigma(x)$ accounts for every pair in the residual sum of
Theorem~\ref{thm:moment}.

\section{From a uniform cutoff bound to irreducibility}\label{sec:cutoff}

Use the coefficient of Proposition~\ref{prop:endo} and the measure $P_x$ of
Section~\ref{sec:kernel}. For a cutoff $T>0$ put
\[
 M_T(x)=\Sigma(x)+\int_{a>T}a\,dP_x(a),\qquad
 L_T(x)=m-1+M_T(x),\qquad \kappa=1/8.
\]
The first quantity is the mass lost by keeping only the terms $B_p\le T$ from the degree-one
primes. Adding $m-1$ records the discrepancy between the two multiplicities. Both
contributions are nonnegative.

\begin{prop}\label{prop:cutoff}
For the data in \eqref{eq:trace} there exist $c_0>0$ and $C<\infty$ such that, for all
sufficiently large $X=e^x$ and all $2m+2\le T\le X^\kappa$,
\begin{equation}\label{eq:cutoff}
 L_T(x)\le C\left(X^{-c_0}+
   \int_{a\le T}\frac{(1+a)^2}{T}\,dP_x(a)+T P_x((T,\infty))\right).
\end{equation}
\end{prop}

The key point is that $C$ is independent of $X$ and $T$. We deduce the main theorems here and
prove Proposition~\ref{prop:cutoff} in Sections~\ref{sec:diagram}--\ref{sec:apply}.

\subsection{Logarithmic averaging}

\begin{proof}[Proof of Theorem~\ref{thm:irred} from Proposition~\ref{prop:cutoff}]
Fix $\ell$ and $\iota$ and put $T_0=2m+2$, $D=X^{1/8}$. For $D>T_0$ integrate
\eqref{eq:cutoff} against $dT/T$ on $[T_0,D]$. Since $L_T(x)\ge m-1$, the left side is at least
\[
                    (m-1)\log(D/T_0).
\]
On the right, interchange the positive integrals. For each $a\ge0$ the two cutoff terms satisfy
\begin{align*}
  \int_{T_0}^{D}\one_{\{a\le T\}}\frac{(1+a)^2}{T}\,\frac{dT}{T}
      &\le\frac{(1+a)^2}{\max(T_0,a)}\le 2(1+a),\\
  \int_{T_0}^{D}\one_{\{a>T\}}T\,\frac{dT}{T}
      &=\big(\min(a,D)-T_0\big)_+\le a.
\end{align*}
Using \eqref{eq:mass} gives
\begin{equation}\label{eq:logcut}
 (m-1)\log(D/T_0)
 \le C\left(X^{-c_0}\log(D/T_0)+\int(2+3a)\,dP_x(a)\right)=O(1).
\end{equation}
The right side stays bounded as $X\to\infty$. Since $m\ge1$ is fixed, \eqref{eq:logcut}
forces $m=1$. The decomposition following \eqref{eq:mult} now has a single constituent of
multiplicity one. Thus $V$ and its dual $r_{P,\iota}$ are absolutely irreducible. The choice
of $\ell$ and $\iota$ was arbitrary.
\end{proof}

\subsection{Power-weighted averaging}

\begin{proof}[Proof of Theorem~\ref{thm:moment} from Proposition~\ref{prop:cutoff}]
With $m=1$ take $T_0=4$, $D=X^{1/8}$ and $a_0=\Sigma(x)$.
For $0<s<\min(1/2,4c_0)$ put
\[
                    J=\int a\min(a,D)^s\,dP_x(a).
\]
Integrate \eqref{eq:cutoff} against $sT^{s-1}\,dT$ from $T_0$ to $D$. By Tonelli's theorem
the left side is at least $a_0(D^s-T_0^s)+J-O_{T_0}(1)$, using the bounded first moment. The
constant term on the right costs $O(1)$. For $a\le D$ the low part contributes at most
\[
 \frac{s}{1-s}(1+a)^2\max(T_0,a)^{s-1}\le 8s(1+a\min(a,D)^s).
\]
It contributes zero for $a>D$. The high part costs at most $sa\min(a,D)^s$ for all $a$. Consequently
\[
                    a_0(D^s-T_0^s)+J\le C'+9CsJ.
\]
Choose $s$ with $9Cs<1/2$. It follows that $J=O(1)$ and $\Sigma(x)\ll X^{-s/8}$.

On $|\log p-x|\le1$ one has $W(\log p-x)\gg1$ and $B_p\ll X$ by \eqref{eq:lrs}. Thus
$B_p^{s/8}\ll\min(B_p,D)^s$ for $B_p\ge1$, giving \eqref{eq:moment} with
$\eps=s/8$. Finally $\sigma([j,j+1])\ll e^{-sj/8}$. Summation against $e^{\beta(j+1)}$ proves
\eqref{eq:residual} for every $0<\beta<s/8$.
\end{proof}

\subsection{Normalization of the truncated trace}
We begin the proof of Proposition~\ref{prop:cutoff}. Choose a smooth function
$0\le\omega_x\le1$ equal to one for $|u|\le\kappa x-2$ and zero for
$|u|\ge\kappa x-1$, with all derivatives bounded independently of $x$. Define
\[
 S(s)=\sum_{B_p\le T}(B_p-m)\,(W\omega_x)(\log p-x-s)\mu_p .
\]
The kernel and the unit-interval mass bounds give, on $|s|\le1/2$,
\begin{equation}\label{eq:sign}
 S(s)=-L_T(x+s)+m P_{x+s}((T,\infty))+O(X^{-c_2})
\end{equation}
for some fixed $c_2>0$, with the same error after any fixed number of derivatives. Indeed the
omitted tails sum geometrically, and the higher powers of rational zeta cost $O(X^{-c_2})$ by
their exponential moment. Each derivative of a retained positive integral is bounded by a
constant times its value at $s=0$. Since $T>2m$, the positive term in \eqref{eq:sign} is at
most $M_T(x+s)/2$.

Fix $0<c_0<\min(c_2,1/16)$. It suffices to treat $L_T(x)\ge X^{-c_0}$. Then
\begin{equation}\label{eq:normalize}
          -S(0)\gg L_T(x),\qquad
     \sup_{|s|\le1/2}\left|\frac{S^{(j)}(s)}{S(0)}\right|\ll_j1 .
\end{equation}
This also disposes of $c\equiv0$, for which $S$ vanishes. We prove the remaining case of
Proposition~\ref{prop:cutoff} in Section~\ref{sec:apply}.

\section{Prime diagrams at successive precisions}\label{sec:diagram}

We give the changes of scale needed in the construction of \cite[\S\S4--5]{VII}. In
particular the number of digits omitted from an observation will be fixed while the number of
digits used to store the Galois data tends to infinity. We specify the rank estimates used
from that construction, since their dependence on precision is important.

\subsection{The Frobenius coefficient and its lattice}
Let $\Gamma$ be the compact image of the representation defining $c$ together with $\chi$.
Set $q=|\cO_E/\lambda|$, $n=\log_q X$, and write $c_p=c(\Frob_p)$. Scale $c$ to be integral
on $\Gamma$ with a unit value, incorporating the scalar in $\lambda_0$. Indeed compactness
prescribes one valuation and we may take an element of the corresponding fractional ideal
outside its next power at $\lambda$, integral elsewhere. Denote the archimedean degrees by
$d_i$ and take $|c_p|_i\ll p^{\alpha_i}$ with $\alpha_i\ge0$. Put $A=\sum_i d_i\alpha_i$. The
distinguished place is marked by $*$.

Factor the table of translates as
\[
                 c(g^{-1}h)=R(h)C(g)
\]
with integral rows and columns of length $r$. Evaluation on $r$ points separating the row
space embeds the integral span of the rows into $\cO_\lambda^r$. Select actual rows giving a
basis modulo $\lambda$ of this free lattice. Their values give $C(g)$ and coordinates in this
basis give $R(h)$. Thus every coordinate row occurs and $C(g)$ has a unit entry for every $g$.

Choose $\rho_0,\theta>0$ with $r\rho_0<1/2$ and $A\theta<\rho_0/4$. Fix an integer $k$ with
$k\theta>3$ and put $u=k+1$, $N=r+u$. Write $U(t)=(1,t,\ldots,t^k)^\tp$. The columns
\[
                 \mathcal C(g)=\binom{C(g)}{U(\chi(g)^{-1})}
\]
generate a full lattice $\Lambda\subset\cO_\lambda^N$. Indeed any dependence would use one of
the last $u$ coordinates. Replacing $g$ by $g^{-1}$ and using centrality shows that a nonzero
combination of $1,\chi,\ldots,\chi^k$ belongs to the translation space. Interpolation in
translation by one good Frobenius separates their distinct eigenvalues $1,p,\ldots,p^k$,
contrary to the exclusion in Section~\ref{sec:arithmetic}.

Fix $N$ basis columns from this generating set. On source side $i$ restrict the Galois label
to the open subset on which $\mathcal C(g)$ agrees with column $i$ modulo $\lambda\Lambda$.
Use $r$ sink types with $R(h)\equiv e_i^\tp\bmod\lambda$ and one unrestricted type for the
small primes. Each of these restrictions has positive Haar measure.

\subsection{Words and scales}
A word of length $j$ is an element of $\cO_E/\lambda^j$. A prefix is its reduction at a
smaller exponent. Take $b$ through sufficiently large multiples of the class order of
$\lambda$ and put
\[
 d=q^{-\theta b},\qquad e^{-t_y}=1+dW_y,\quad |W_y|\le1,\qquad
 R_*=q^{b/d_*},\quad R_i=1\quad(i\ne *).
\]
Here $R_i$ are real scales, distinct from the row function $R(h)$. In a fixed integral basis
of $\cO_E$ use nearest lattice rounding, denoted by brackets. Representatives of words of
length $b$ are taken in a fundamental parallelepiped for a generator of $\lambda^b$ of sizes
$\asymp R_i$. Such a generator exists by Dirichlet's unit theorem, since $\prod
R_i^{d_i}=q^b$. We use this argument for other sizes with the same product constraint below.

Let $\Pi_D$ generate $\lambda^{s_0}$ with $s_0\asymp n$ chosen so that $|\Pi_D|_i\asymp
X^{t_0}$ at all places, where
\[
                  t_0>12+(1+\kappa)(w+1+\max_i\alpha_i).
\]
Set $M=b+s_0$. The bottom precision is $j_0=b+\lfloor\rho_0 b\rfloor+O(1)$, adjusted for
principality. Double it successively up to $M$, shortening the last step. Each pair
$j<J\le2j$ uses a diagram at upper precision $J$, with near primes of size $L_j=j^{100}/d$
and vertical width $H_j$ the next dyadic integer above $j^{40}/d$. The bottom diagram uses
$j=J=j_0$. The far diagram uses
\[
          L=X^{1-\kappa},\qquad H\asymp\sqrt{L/d},
\]
rounding the width down to a multiple of the largest near width. In all limiting comparisons
we first let $X$ grow with $b$ fixed.

\subsection{Incidence and length estimates}

Follow the simultaneous realization of \cite[\S5]{VII}. Its objects have an additive length
$|\,\cdot\,|$ and exact tensor product with multiplicative length. We normalize the common
domain to length one and measure the defect of a map by the sum of its kernel and cokernel
lengths. The rank and realization results used here are those of
\cite[\S\S15,17,19,29--32]{II} in the form used in \cite[\S5]{VII}.

A vertex consists of a time cell and a label in a finite quotient reading the prescribed
rows, columns and cyclotomic residues. Use normalized Haar measure times Lebesgue measure,
with constant probability density on each side. Write $\mu_y$ for source cell mass and $b_z$
for the density on the sink side containing $z$. Near sink intervals are disjoint fixed
translates of a unit interval shifted by $\log L_j$. The two far sides have unrestricted
labels and intervals
\[
 [(1-\kappa)x,(1+\kappa)x],\qquad [(1+\kappa)x+2,(1+\kappa)x+3].
\]
Thus $b_z=(2\kappa x)^{-1}$ on the first far side. Use nested dyadic source meshes of size
$\asymp q^{-3Kj}$ and sink meshes of size $\asymp q^{-Kj}$, with $K$ sufficiently large. Far
meshes are of sizes $\asymp X^{-3K_1}$ and $\asymp X^{-K_1}$, refining the source partitions
with $K_1$ large enough.

For an edge $e=(y,z)$ the source cell translates by $\log p$ into the sink cell, and
$h_z=g_y\Frob_{\mathfrak p}$ for a place $\mathfrak p$ over $p$ in the finite Galois field
$K_0$ of labels. Write
\begin{equation}\label{eq:edges}
 f_e=b_z\mu_p\sum_{\mathfrak p}
        \frac{[(K_0)_{\mathfrak p}:\Q_p]}{[K_0:\Q]},\qquad l_e=\mu_y f_e .
\end{equation}
The sum uses the places giving that edge. At the reading precision $R(h_z)C(g_y)=c_p$ and
$\chi(h_z)=p\chi(g_y)$. Choose the cyclotomic precision large enough to separate the primes.
For each pair of vertices there is at most one edge. Discard sources crossing a shifted sink
boundary and restore them as edgeless vertices when comparing sides. Summing over primes and
boundaries gives relative volume $O(q^{-Kj})$ near and $O_b(xX^{1+\kappa-2K_1})$ far.

The maps from the domain to vertices and then to edges are quotient maps with commuting
squares. The maps to a complete vertex side are injective, with defect $O(\epsilon)$, and the
maps to all edges between two complete opposite sides have defect $O(\epsilon)$. A vertex at
$y$ has length $\mu_y(1+O(\epsilon))$ and an edge has length $l_e$. On each opposite side the
outgoing weights sum to one with mean absolute error $O(\epsilon)$ under the source measure.
For any subset $I$ of outgoing edges the map from the vertex to their sum has kernel length
at most
\begin{equation}\label{eq:erase}
              \mu_y\left((1-\sum_{e\in I}f_e)_++O(\epsilon)\right).
\end{equation}
For the edgeless exceptions we use their entire length. The bounds used here are
\begin{equation}\label{eq:defects}
 \epsilon_j\ll j^{-39},\qquad
 \epsilon_X\ll_b n^{C_1}L^{-1/2},\qquad \max_e f_e\ll\epsilon .
\end{equation}

Here are the scale checks for these applications of \cite[\S5, in particular the vertex,
mixing and erasure estimates]{VII}. Congruence quotients of the fixed matrix group at
precision $O(j)$ have log order $O(j)$, including the additional precision for separating
primes. They are unramified outside a fixed finite set, so their log root discriminants are
$O(j)$. The compositum has log order $O(n)$ by geometric summation. Inflate every coarse
profile to this common field. Only irreducibles factoring through the coarse quotient occur
in its spectral energy by averaging over the kernel. Thus its conductor and mesh bounds still
cost $O(j)$.

For a near scale the source, sink and mixing errors are bounded in sum by
\[
     O\big(j/(dH_j)+jH_j/L_j+j/\sqrt{L_jd}\big)=O(j^{-39}).
\]
For the long far interval the sink energy divided by $H$ is $O(nH/L)$, since $e^t\gg L$,
$\int b_z=1$ and $\int b_z^2\le1$. Its horizontal mass is $O(H/L)$. The source error is
$O(n/(dH))$. In the mixing estimate take a nonnegative unit $L^2$ source test and sink
profile $e^{-t}b_z$. The energies are $O(n/d)$ and $O(n/L)$, so Cauchy--Schwarz costs
$O(n/\sqrt{Ld})$. For displacements at higher powers sum $O(n/\sqrt{2^aLd})$ over dyadic
pieces starting at $2^aL$, using translation invariance of the $L^2$ bound and the
exponential displacement weight. The archimedean tail costs $O(1/(L\sqrt d))$. A single edge
has weight $O(n/L)$ and duration ratio $O(n/L+n/(dH))$. The rank estimate for a selected
family from one source charges its energy once, giving \eqref{eq:erase} with relative loss
$O(n/(dH))$, uniformly in the subset. This proves \eqref{eq:defects} with the stated dependence.

Retain the finite list of profiles, widths, permutations and quotient maps in one realization
as in \cite[\S5]{VII}. Repeat a smaller width by direct sum to the larger width using the
radix isomorphism there. The repeated common domain identifies with the larger domain, and
its source sum maps to the corresponding masks at larger width, then to their refinements.
Use reciprocal full volume as source height also on restored cells. The maximum-profile
kernel formula gives injectivity on complete source sides. The image of the comparison
contains the common domain image, so the comparison defect is at most the sum of the two side
defects. This uses no comparison between distinct sink systems.

\section{A variance gap with a fixed number of omitted digits}\label{sec:layers}

\subsection{Flags, readings and means}

Recall the conventions of \cite[Proposition~3.9]{II} and \cite[\S6]{VII}. A flag $F$ on an
object $V$ is a decreasing family $F_s$ of upper levels, left continuous for the gap
$\Delta(U,W)=|U+W|-|U\cap W|$, with limits $V$ and $0$ at the two ends. Its measure has tails
$|F_s|$. The pair measure of $F,G$ has joint tails $|F_s\cap G_t|$. Write $\langle
F,G\rangle$ for its product integral, $\|F\|$ for the resulting norm and $\rho(F,G)$ for the
$L^2$ distance in this pair measure. For flags bounded by $h$,
\[
 d_F(U)=\int_{-h}^h|F_s\cap U|\,ds-h|U|,\qquad
 \langle F,G\rangle=\int_{-h}^h d_F(G_s)\,ds-hd_F(V).
\]
The strict level of $F+G$ at $s$ is the join of $F_a\cap G_b$ for $a+b>s$. Its squared norm
is $\|F\|^2+2\langle F,G\rangle+\|G\|^2$. Pairing is superadditive under flag addition. The
mean $\mean$ of a finite probability law minimizes expected squared distance, with
\begin{equation}\label{eq:mean}
 D(F):=\inf_J\E\rho(F,J)^2=\E\|F\|^2-\|\mean\|^2,\qquad
 \E\langle F,J\rangle\le\langle\mean,J\rangle
\end{equation}
and equality in the pairing at $J=\mean$. The minimum increases by at least $\rho(J,\mean)^2$
on testing at $J$. We call $D$ the variance. Coupling two laws bounds the difference of their
square roots of variance by the root mean square distance.

A reading pulls back the direct sum of output flags through a side map, using inverse images
through height $h$ and zero above $h$. A commuting comparison of defect $\epsilon$ with
corresponding digit levels changes first moments by $O(h\epsilon)$ and pairings, second
moments and variances by $O(h^2\epsilon)$, by \cite[\S6, stability and functoriality]{VII}.
Indeed the level gaps cost at most the defect, and integrating over the levels in the pairing
or the supremum formula for the energy gives these bounds. Direct sums add energies, so
repetition with normalization preserves variance.

On the digit register of \cite[\S6]{VII} divide scores by $\sqrt{\log q}$. A balanced
observation partitions the strings into fibers of equal size. Encode it first in a bijection
of strings and put the positive Gaussian score on the revealed positions and zero elsewhere.
Its flag is independent of the encoding, with variance one per revealed digit in the score
measure. Two such scores have a centered Gaussian pair law. For nested observations the
pairing is the smaller digit count. If the first reveals $a$ digits and the two conditional
entropies in base $q$ are $e,e'$, the distance is at most $\sqrt e+\sqrt{e'}$ and the pairing
at least $a-e-\sqrt{ee'}$, where $e$ is the entropy of the first given the second. We use the
permutation invariance and entropy bounds of that section, including invariance of a full
negative score on a later block under permutations controlled by the preceding block. At
precision $j$ we clip at $h=j^{11/20}$. For $O(j)$ observed positions all clipping errors in
the first two moments decay faster than every inverse power of $j$.

\subsection{Two metric estimates}

For any coupling of bounded flag laws $P,Q$ one has
\begin{equation}\label{eq:lip}
             \rho(\mean(P),\mean(Q))\le\E\rho(P,Q).
\end{equation}
Indeed put
\[
 [A,B;C,D]=\tfrac12\big(\rho(A,D)^2+\rho(B,C)^2
                               -\rho(A,C)^2-\rho(B,D)^2\big).
\]
The squared distance to a fixed point along $(1-t)A+tB$ is at most its affine interpolation
minus $t(1-t)\rho(A,B)^2$, by the sum inequality. The midpoint of $A,D$ tested against $B,C$
and the triangle inequality give $2[A,B;C,D]\le\rho(A,B)^2+\rho(C,D)^2$. Subdivide $A,B$ and
$C,D$ into $s,t$ equal pieces. Telescoping gives the bound
$(t/s)\rho(A,B)^2+(s/t)\rho(C,D)^2$ for twice the bracket. Optimize the ratio to get
$[A,B;C,D]\le\rho(A,B)\rho(C,D)$. The two variance inequalities for the means $U,V$ give
$\rho(U,V)^2\le\E[P,Q;U,V]$, proving \eqref{eq:lip}.

We also record the quantitative part of the common-prefix argument of \cite[\S6]{VII}.
Partition the positions into successive blocks. In reading $i$ the observed subset of blocks
is fixed at all outputs, and all encodings induce the same partition at each prefix boundary.
In a reference encoding let $X_i$ be the sum of the unit Gaussian scores in that subset and
$Y=\sum a_i[X_i]_h$, with nonnegative weights and $[\,\cdot\,]_h$ denoting clipping. For the
readings $F_i$,
\begin{equation}\label{eq:prefix}
          \sum_i a_i d_{F_i}(U)\le-d_{-Y}(U)+O(h\epsilon\sum a_i).
\end{equation}
Here $-Y$ is the function in the reference coordinates. To see this let $R_0$ be the sum of
the scores of all prefixes. The coefficients of $R_0+X_i$ in prefix scores are nonnegative,
so $D_i=R_0+[X_i]_h$ is common to all encodings by taking joins and meets with $R_0\pm h$. On
outputs superadditivity bounds the reading integral by $b_i=d_{D_i}-d_{R_0}$. This difference
changes on nested tests by at most $h$ times their length difference. For the map $A_i$ with
kernel $K_i$, tensor exactness gives
\[
                  b_i(A_i U)=b_i(U+K_i)-b_i(K_i).
\]
Pullback adds at most $h|K_i|$, so the total error is at most $3h|K_i|$. Sum in reference
coordinates and use superadditivity on the weighted sum and then on adding $-Y$. This proves
\eqref{eq:prefix} even with an arbitrarily large always omitted block. For probability
weights testing at the levels of the mean bounds its squared norm by
$\|Y\|^2+O(h^2\epsilon)$, using \eqref{eq:mean} and $2ab\le a^2+b^2$.

\subsection{The endpoint observations}

At precision $J$ use $r$ words $v$ of length $J$, two vectors $x,x'$ of $u$ words each of
length $b$, and any common inactive positions. The active count is $T_J=rJ+2ub$. Choose a row
$\ell_y$ from the residue of $C(g_y)$ through $b$ digits with $\ell_y C(g_y)=1$ there. Write
\[
             m_y=\ell_yv\bmod\lambda^b,\qquad
             o=v-C(g_y)m_y\bmod\lambda^J,
\]
using the fixed representative for $m_y$. The residual $o$ has $rJ-b$ free digits. Let
\[
         w_y=(P_0(W_y),W_y,\ldots,W_y^k)^\tp ,
\]
where $P_0$ has degree at most $k$, constant term one and uniformly bounded coefficients at
every embedding. At the final endpoint observe
\begin{equation}\label{eq:reading}
                 o,\quad x',\quad x-[w_y m_y]\bmod\lambda^b .
\end{equation}
Initially omit the shift of $x_0$. Both readings reveal $T_J-b$ digits, because $m_y$ runs
freely on each fiber. Choose a source side uniformly, pulling its reading to the common
domain. Let $D_0,D_1$ be the variances at the two endpoints of the far diagram.

\begin{prop}\label{prop:gap}
In the successive limits specified in Section~\ref{sec:diagram},
\begin{align}
 D_i&\le b+o_{X;b}(1),\nonumber\\
 D_1-D_0&\ge b\left(\frac1{N-1+r\rho_0}-\frac1N\right)
                          -o_b(b)-o_{X;b}(1).\label{eq:gap}
\end{align}
Here $o_{X;b}(1)$ tends to zero at fixed $b$, then $o_b(b)/b$ tends to zero. The bounds are
uniform over the indicated polynomials.
\end{prop}

\begin{proof}
The first inequality follows by testing against the full active score, using nesting. For the
second, freeze $W_y$ at the center of its bottom source cell throughout the tower. The
change in every shifted word takes only boundedly many values since
$q^{b/d_*}q^{-3Kj_0}/d=o_b(1)$. Both conditional entropies are bounded, so the change in root
variance is $O(1)$ at the two endpoints. Within the tower the frozen readings agree on common
low digits.

\paragraph{Passing up one layer.}
For $j<J$ compare the low reading $A_i$ on the first $j$ digits of $v$ and the slots with the
full reading $F_i$ on side $i$. The comparison of the low reading with the preceding diagram
costs $O(j^{11/10}j^{-39})$ in variance by \eqref{eq:defects}. Use the larger adjacent
clipping height for the comparison. At the final comparison add $O_b(n^{11/10}\epsilon_X)$.
These estimates use the quotient square of Section~\ref{sec:diagram} with identical low
readings on every refined piece.

Choose $\Pi_j$ generating $\lambda^j$ with
\[
      |\Pi_j|_a\asymp R_a q^{u_a(j-b)},\qquad
      u_a>\theta\alpha_a/\rho_0,\quad \sum d_a u_a=1 .
\]
This is possible since $A\theta<\rho_0/4$. For $p\asymp L_j$ we have
\[
   |c_p m_y/\Pi_j|_a\ll j^{100\alpha_a}
            q^{\theta b\alpha_a-u_a(j-b)}\ll q^{-c_2 j}
\]
for some $c_2>0$. Each $|\Pi_j|_a^{-1}$ is exponentially small as well.

On the $a$th row sink side let $G_a$ read the $J-j$ high digits of $R(h_z)v$, for $1\le a\le
r$. Given \eqref{eq:reading} one knows $R(h_z)o$. The two row values differ by $c_p m_y$ on
the edge. The low representative of $R(h_z)v$ divided by $\Pi_j$ is uniform on a grid in the
fundamental box, since the row has a unit entry. A carry can occur only in an exponentially
thin boundary strip. Counting grid cells intersecting that strip, with diameter
$O(\max_a|\Pi_j|_a^{-1})$, gives exponentially small probability, without independence of
$m_y$. Thus the conditional entropy of the high row given the full observation is $O(j^{-50})$.

Interleave the high positions after the complete low block. Replacing row $a$ by $R(h_z)$
preserves every such prefix partition. Indeed the substitution is the identity modulo
$\lambda$, so it and its inverse preserve the extra power of $\lambda$ in the initial entries
of a partially read layer. Put $s=r(J-j)$. The pair comparisons through one opposite pair of
sides at a time give
\begin{align*}
 \|F_i\|^2&=\|A_i\|^2+s+O(j^{-12}),\\
 \langle F_i,A_i\rangle+\sum_a\langle F_i,G_a\rangle
                    &\ge\|A_i\|^2+s-O(j^{-12}).
\end{align*}
The first pairing uses nesting. Each other pairing uses the entropy bound on the
corresponding edge sum, with the defect charged by \eqref{eq:defects}.

For a low flag $A$ set $\mathcal T(A)=(r+1)\mean(A,G_1,\ldots,G_r)$ with equal probabilities.
This is a contraction by \eqref{eq:lip}. In \eqref{eq:prefix} applied to the $G_a$ with unit
weights, $-Y$ uses only the high positions, is centered and has squared norm at most $s$. It
is independent of the extension of $A$ by tensor exactness. For $J'=\mathcal T(A)$ we obtain
\[
 \|J'\|^2\le\langle A,J'\rangle-\langle -Y,J'\rangle+O(j^{-16})
           \le\sqrt{\|A\|^2+s}\,\|J'\|+O(j^{-16})
\]
by the bracket inequality. Hence $\|\mathcal T(A)\|^2\le\|A\|^2+s+O(j^{-16})$. By
\eqref{eq:mean}, $\langle F_i,\mathcal T(A_i)\rangle$ dominates the sum of the pairings
above, giving $\rho(F_i,\mathcal T(A_i))\ll j^{-6}$. Test at the image of the low center to
obtain $\sqrt{D(F)}\le\sqrt{D(A)}+O(j^{-6})$ for the initial endpoint.

\paragraph{Passing down one layer.}
For the final endpoint let $W^-$ be the clipped negative full score on the high positions.
Changing the high digits of $v$ to those of $o$ permutes them under control of the complete
low block. This preserves $W^-$, since before clipping the negative high score is the
sum of the positive full low score and the negative full score on both blocks. Both are
invariant under this permutation. The low and high positions are independent in this
encoding. Up to $O(j^{-15})$ the three pairings are
\[
      \langle A_i,W^-\rangle=0,\qquad
      \langle F_i,W^-\rangle=-s,\qquad
      \langle A_i,F_i\rangle=\|A_i\|^2 .
\]
As $\|W^-\|^2=s+O(j^{-15})$, the norm formula and superadditivity give $\rho(A_i,F_i+W^-)\ll
j^{-6}$. Addition of $W^-$ contracts distance by expanding squared distances and applying
superadditivity to the four pairings. Testing at the translated center gives
$\sqrt{D(A)}\le\sqrt{D(F)}+O(j^{-6})$, retaining the inactive positions. Both directions have
summable errors on the doubling sequence.

\paragraph{The bottom comparison.}
Initially the $u$ spares and $x_0$ are common observed slots. Put $T=T_{j_0}$, $a=(u+1)b$,
$F_0=T-a$. Test with $(1-b/F_0)$ times the full active score plus $(b/F_0)$ times the
common-slot score. Its squared norm and pairing with every initial reading are
$T-2b+b^2/F_0+o(1)$ by nesting. Thus the initial bottom variance is at most $b-b^2/F_0+o(1)$.

At the unrestricted bottom sinks apply the shear of \cite[\S7]{VII}. Write $w_y=C_P U(W_y)$.
The inverse of $C_P$ is bounded since its top left entry is one and all subsequent rows are
coordinate rows. Compose $C_P^{-1}$ with substitution on monomials by
\[
              t\longmapsto e^{t_z}(1+dt)-a_z,\qquad
              a_z=\lfloor e^{t_z}\rfloor .
\]
The resulting matrix $A_z$ has polynomial size in $j_0$, since $L_{j_0}d=j_0^{100}$.
Precompose on the spares by subtracting $[A_zx]$ and add $[A_z(x-[w_y m_y])]$ using the
observed representative. The difference from the desired shift $-[A_z w_y m_y]$ has only
polynomially many values. Indeed the change of representative is a multiple of the length-$b$
generator with polynomially bounded coefficients, and the rounding errors grow at most
polynomially. This costs $O(\log j_0)$ conditional entropy. Replacing the shifted vector by
$U(p-a_z)m_y$ before rounding costs at most
\[
      O_k\big(q^b j_0^{100(k-1)} L_{j_0}q^{-Kj_0}\big)=o(1)
\]
at each place. Now apply the exact invertible modular substitution
$t\mapsto(t+a_z)/\chi(h_z)$. The spare shift becomes $U(\chi(g_y)^{-1})m_y$. Thus $(v,x')$
modulo $\lambda^b$ varies on a fiber by $m_y\mathcal C(g_y)$.

Choose fixed $a_0$ with $\lambda^{a_0}\cO_\lambda^N\subset\Lambda$. Reveal the last $a_0$
digits of $m_y$. In the lattice basis replace vector $i$ by $\mathcal C(g_y)$ on side $i$.
The change is the identity modulo $\lambda$ in that basis. Encode the coset of $(v,x')$
modulo $\Lambda$, then $b-a_0$ interleaved layers in this basis. They are well defined
because $\lambda^b\cO_\lambda^N\subset\lambda^{b-a_0}\Lambda$. All prefixes are common. The
only free coordinate on each refined fiber is coordinate $i$, which runs through its full
range once. Complete the encoding by the fiber number for fixed coset and fixed other
coordinates. Uniformity gives exactly $q^{T-N(b-a_0)}/[\cO_\lambda^N:\Lambda]$ such fibers.
This last block is always observed.

Thus $N(b-a_0)$ active positions are observed with probability $1-1/N$ and the rest with
probability one. By \eqref{eq:prefix} the squared norm of the mean is at most
$T-2(b-a_0)+(b-a_0)/N+o(1)$. Each squared norm is $T-(b-a_0)+o(1)$. Undoing the shear costs
$O(\sqrt{\log j_0})$ in root variance, so the final bottom variance is at least $b-b/N-o(b)$.
Both bottom variances are $O(b)$. Summing the layer estimates and undoing the two time
freezes therefore costs $o(b)+o_{X;b}(1)$ in variance. Substituting $F_0=(N-1+r\rho_0)b+O(1)$
proves \eqref{eq:gap}.
\end{proof}

\section{Transport on a bounded interval of levels}\label{sec:transport}

\subsection{Localizing the variance}
Write $V$ for the domain, $\mu_F$ for the score measure of $F$ and $Z$ for a bounded
reference flag on $V$. Let the readings \(F_i\) satisfy
\begin{equation}\label{eq:int1}
            Z_{s+h}\subset (F_i)_s\subset Z_{s-h}
\end{equation}
for all \(s\), with fixed \(h>0\). Let \(d_F(U)\) be the integral on a subobject and \(a_i\)
nonnegative probabilities of total one. Define
\[
 J(t)=\sum a_i\int(x-t)_+\,d\mu_{F_i}(x)
      -\sup_U\big\{\sum a_i d_{F_i}(U)-t|U|\big\}.
\]
By the energy formula in \cite[\S6]{VII}, \(2\int_{\mathbf R}J(t)dt\) is the variance of this
law, i.e. its minimum expected squared distance to a single score. This also follows directly
by subtracting the energy formula from the same formula applied separately to every reading.

\begin{lemma}\label{lem:strike} For each strike \(t\), clipping every reading to
\([t-2h,t+2h]\) leaves \(J(t)\) exactly unchanged.
\end{lemma}
\begin{proof}
In both optimization problems we can restrict to
\[
              Z_{t+h}\subset U\subset Z_{t-h}.
\]
First adjoin \(Z_{t+h}\), then intersect with \(Z_{t-h}\). In the first step each score
integral increases by at least \(t\) times the length increment, since its levels through
\(t\) contain the adjoined subobject. In the second we discard at most \(t\) times the
removed length since all levels above \(t\) are in \(Z_{t-h}\). These inclusions still hold
after clipping. This proves the restriction. For any such \(U\) at \(s>t+2h\) all levels are
in \(U\). Thus the change of the objective from the upper cut is independent of \(U\) and
equals the change of the first term in \(J(t)\). At \(s<t-2h\) the levels contain \(U\), so
the lower cut contributes nothing to either change.
\end{proof}

By Lemma~\ref{lem:strike} we can translate the clipped flags by \(-t\) and use height $2h$.
Here $V=\cD$ is the common domain tensored with the digit register. On any set $I$ of active
outputs, let $P_{i,s}^I$ be the
map to their sum on side $i$, each taken modulo the level at $s$. Use the cost
\[
 C_t(I)=\inf_{U\subset\cD}\left\{
      2h|\cD/U|+\frac1N\sum_{i=1}^N
            \int_{t-2h}^{t+2h}|P_{i,s}^I U|\,ds\right\}.
\]
At a sink use its vertex domain and incident edges, grouped by source side. For the full set
of outputs with $a_i=1/N$, write $C_t=C_t(I)$. Then
\begin{equation}\label{eq:int2}
 C_t=J(t)+\sum_i a_i\int_t^{t+2h} (|V|-|(F_i)_s|)\,ds.
\end{equation}
In fact it equals \(2h|V|\) minus the clipped strike supremum. The integrated difference of
the second terms in \eqref{eq:int2} for any two systems on the same domain is minus \(2h\)
times the difference of their mean traces \(\sum a_i d_{F_i}(V)\), by Fubini. Integrate
differences, since individual costs need not vanish as \(t\to+\infty\).

\subsection{The moving observation}

Identify $E_\R=E\otimes_\Q\R$ with its real and complex coordinates. Measure displacements by
\[
                   \normg{v}=\max_a R_a|v|_a/|\Pi_D|_a .
\]
Use the far diagram with $s_0$ inactive digits, combining these digits, represented by $b'$,
with $x_0$ into $\widetilde x_0=\Pi_D x_0+b'$ modulo $\lambda^M$. At a source $y$ replace the
observation of $x_0$ by
\begin{equation}\label{eq:long}
 \left[(\widetilde x_0-Jm_y+L_y o)/\Pi_D\right]\bmod\lambda^b.
\end{equation}
All other slots remain fixed. Here $L_y$ is a uniform row modulo $\lambda^M$ and $J$ is a
rounded grid corner near a parameter $\zeta_y\in E_\R$. Use fixed representatives for $o$.
The brackets are equivariant for lattice translations, so the displayed word is well defined.
Round the coordinate steps of lengths $|\Pi_D|_a/R_a$ to lattice vectors, taking both axes at
complex places. In scaled coordinates the step matrix tends to the identity for fixed $b$.
Translate each grid independently and uniformly modulo its cells. Its rounded corners differ
by fixed integral steps.

Choose the positive full flag on the \(v\) coordinates, zero on the other coordinates. Clip
it at absolute height \(H_0=n^{11/20}\) in digit units, and call the result \(Z\). This flag
is invariant under every permutation of the long word controlled by \(v\), by
\cite[\S6]{VII}. In particular it is invariant under the sink period permutation, which also
moves the inactive digits. It is also invariant under translating the long word by an
integral multiple of the omitted word. Tensor by the identity on the arithmetic factor
everywhere. Use this same reference flag on every vertex, edge and domain.

For the positive observation flag at each corner first clip at \(H_0\), calling the result
\(P\), and use the levels
\begin{equation}\label{eq:int3}
                 F_s=(P_s\vee Z_{s+h})\cap Z_{s-h}.
\end{equation}
These are decreasing and left continuous, by contraction of meet and join. All flags are
bounded by \(H_0+h\). Take the face joins described below after this operation. They too
satisfy \eqref{eq:int1}. At the sources the full law satisfies \eqref{eq:int1} after
pullback. Indeed the side domain maps are injective and tensor the identity on the digits.
Inverse images of the constant levels of \(Z\) therefore reproduce those levels. At a sink no
order bound on its pulled-back flags is needed. We use its costs only for derivative comparison.

\paragraph{Endpoint control.} For any two flags \(P,Z\) the squared distance between \(P\)
and \eqref{eq:int3} equals the pair integral of \((|P-Z|-h)_+^2\). One can verify it without
choosing simultaneous coordinates for a triple. The levels of \eqref{eq:int3} satisfy
\[
 |P_a\cap F_s|=
 \begin{cases}
 |P_a\cap Z_{s-h}|,& a\ge s,\\
 |P_s\cap Z_{s-h}|+|P_a\cap Z_{s+h}|-|P_s\cap Z_{s+h}|,&a<s .
 \end{cases}
\]
The second equality is the modular law twice, using \(P_s\subset P_a\) and \(Z_{s+h}\subset
Z_{s-h}\). These are exactly the tails obtained by clipping the first coordinate of the pair
into the interval of radius \(h\) around the second.

Before either absolute clipping, each corner score paired with the reference is Gaussian by
\cite[\S6]{VII}. Its difference has variance \(O_k(b)\) independently of \(n\). Indeed, the
observation contains the balanced residual \(o\) of length \(rM-b\), which is also determined
by \(v\). Both observation and reference have nested encodings with this residual, giving
distances \(\sqrt{2ub}\) and \(\sqrt b\) from the residual in digit units, with \(u=k+1\).
Nesting holds even with the randomized long word. Absolute clipping does not increase the
difference in the pair law. Take \(h=b\) with \(b\) sufficiently large and fixed. By the
Gaussian tail the change in \eqref{eq:int3} has distance \(o_b(1)\), uniformly in \(n\).

\subsection{Interpolation and the distribution of costs}

At a grid vertex $v$, $J$ is its rounded position. Let $F_v$ denote its flag after both
clippings. At each cubical face $C$ (including a whole grid cell) take the flag $J_C$ whose
levels are the joins of the levels of the $F_v$ over its vertices. Finite joins contract gap
in each argument, giving left continuity. Use the barycentric subdivision of the cubes. At a
parameter point in a simplex, take the descending chain of faces
$C_0\supset\cdots\supset C_s$ of that simplex and its barycentric coordinates
$t_0,\ldots,t_s$, in that order. With a single uniform threshold $u\in[0,1]$ common to all
sources, use $J_{C_i}$ for the largest $i$ with $a_i=\sum_{j\ge i} t_j\ge u$, starting with
$a_0=1$. These flags have decreasing levels in the chain index, so using $J_{C_i}$ is
equivalent to activating the outputs $J_{C_0},\ldots,J_{C_i}$ together. On a boundary all
extra faces have probability zero, hence the rule agrees on either side almost surely. For
any one source the probability of using face $i$ equals $t_i$.

All grid corners in the same cell give observations of mutually bounded conditional entropy,
with absolute bound independent of $b$ for $X$ sufficiently large depending on $b$. Indeed
$o$ is known, and the difference in $J$ times $m_y/\Pi_D$ is bounded at all places, by the
definition of the spacings. Rounding changes this by a bounded amount in the fixed lattice.
Thus the clipped scores have pairwise distance $O(1)$ by the entropy bound and the triangle
inequality. Each join has distance $O(1)$ to any one of these scores. To see this, let $J$ be
the level join, and $P$ any reference score. For levels $s<t$,
\[
 |J_t|-|J_t\cap P_s|\le\sum_v (|(F_v)_t|-|(F_v)_t\cap P_s|).
\]
This is the image inequality modulo $P_s$. Integrate twice over $s<t$ to bound the expected
square of the positive part of $J-P$ by the sum of the corresponding bounds for $F_v-P$ in
their pair laws. The negative part is bounded by that of any single $F_v-P$, since $J_t$
contains $(F_v)_t$. This proves the assertion, including for an arbitrary reference within
bounded distance of all the corners. The number of corners is fixed.

At either endpoint we will have $\normg{\zeta_y-\Pi_D P_0(W_y)}=O(1)$ for the final shift or
$\normg{\zeta_y}=O(1)$ for the initial shift. Subtracting the rounded value of $L_y o/\Pi_D$
from \eqref{eq:long} leaves a bounded lattice error from the deterministic word, since
$|m_y|_a\ll R_a$ and $b'/\Pi_D$ stays bounded. The two conditional entropies are bounded. The
preceding join estimate therefore bounds the change in root variance by $O(1)$ at either
endpoint, independently of $b$. Side comparisons cost $O((H_0+h)^2\epsilon_X)$ in squared
distances.

Set $\epsilon=\epsilon_X$. Index outputs by all the faces in each chosen chain, always in the
original source-side group. The old and new maps in the exchange lemma of \cite[\S8]{VII} are
the maps to the corresponding level quotients. The lemma applies without any centering of the
scores. For multiple active outputs at one vertex the nested levels reduce their joint image
length to that of the smallest active level. First activate the whole-cell flags at every
vertex in a fixed order. Activate all other increments in decreasing order of their weights
$a_i$. These weights have no atoms for $i\ge1$ since on each simplex they are nonconstant
affine functions of a uniform position. They are strictly ordered at the same vertex almost
surely. At each sink the order of increments is induced from the source order.

The threshold average at fixed grids and rows is the cost of all whole-cell flags plus the
sum of the other increments times their activation weights. This follows by telescoping as in
the Lov\'asz extension formula. The full set function is submodular by the exchange lemma. In
particular this average is convex in the weights, since it is the maximum of the sums using
marginal vectors of all orders after the whole-cell flags. Sorting any neighboring inversion
can only increase the sum by submodularity.

Let $m_{y,i}$ and $m_{e,i}$ be the increases in cost when activating the $i$th output at
a source or edge in this order, including the initial activation. The distribution bound
of \cite[Lemma~8.3]{VII} takes the form
\begin{equation}\label{eq:marginal}
 \sum_{e,i}|m_{e,i}-f_e m_{y(e),i}|\ll h\epsilon .
\end{equation}
Here both sink sides are pooled, with the same flags at the edge and its source. To verify
it, regard each increment at $y$ as a new map to a level quotient of its vertex. The exchange
lemma of \cite[\S8]{VII} compares its marginal to those on
any subset $S$ of incident edges with error
${4h}\mu_y((1-\sum_S f_e)_++O(\epsilon))/N$ by erasure, exactly as for a single new output.
Old outputs include all copies of earlier increments, including those at the same vertex. In
the convention with restored edgeless vertices their marginals are bounded directly by four
times $h$ times their lengths divided by $N$, and the exponentially small total mass can be
absorbed in $\epsilon$. The bound on total sink marginals is twice the total source cost plus
$O(h\epsilon)$, by testing each sink sum on the source image and using its cokernel defect.
All increments telescope. Sort the pooled ratios $m_{e,i}/f_e$ for each $(y,i)$ and use the
cheaper half, dropping at most one fractional edge. The drop costs $O(h\mu_y\epsilon/N)$,
since $f_e=O(\epsilon)$. If $M_{y,i}$ is the pooled sum, $s_y$ the total edge weight and
$\Delta_{y,i}$ the sum of absolute deviations from a weighted median times the weights, then
\[
 M_{y,i}-\Delta_{y,i}\ge2m_{y,i}-O(h\mu_y(|2-s_y|+\epsilon)/N).
\]
Summation, the bounded number of increments and the mean outgoing bound give
$\sum\Delta_{y,i}+\sum|M_{y,i}-2m_{y,i}|\ll h\epsilon$. Recentring the median at $m_{y,i}$
gives \eqref{eq:marginal} by the triangle inequality.

\subsection{Integrating derivatives}

For the source system and each local sink system integrate the expected differences
\(C_t(\zeta)-C_t(0)\)
in \(t\), calling the resulting functions \(F(\zeta)\) and \(F_z(\zeta)\) respectively. This
use of \(F\) for an integrated cost is separate from \eqref{eq:int3}. At each parameter
choose uniform translated integral grids, rows and a common threshold as above. A chain
inside a simplex begins by activating its whole-cell join, which is always present. Further
activations only decrease its levels. All nested chains have the same fixed upper bound on
their number of entries.

Let an output on a vertex or edge of length \(l\) move from one allowable flag to another. At
level \(s\) the old and new levels both contain \(Z_{s+h}\) and lie in \(Z_{s-h}\). On any
fixed test subobject the absolute change of image length is at most
\[
                l (|Z_{s-h}|-|Z_{s+h}|).
\]
To prove this, hold all other outputs fixed and compare both with replacing that level by
\(Z_{s-h}\). Additional detection occurs on the kernel of the other outputs and is bounded by
the length of the quotient between the two extreme digit levels. Taking infima in the cost
formula preserves the bound after integration in \(s\). Integrating also over \(t\) gives the
uniform bound
\begin{equation}\label{eq:int4}
    \int_{\mathbb R}\int_{t-2h}^{t+2h}
          l(|Z_{s-h}|-|Z_{s+h}|)\,ds\,dt=8h^2l.
\end{equation}
The factor \(1/N\) can be dropped in this upper bound. This holds also for each moving
marginal after its whole-cell flag. Hence changing arbitrary outputs at a subset of edges
changes the integrated expected cost by at most \(8h^2\sum l_e\) there, by telescoping. This
uses replacement by another full observation, never deletion of the initial join.

Couple the edge data to their source data, which are independent across the edges at each
fixed sink because that sink meets a source at most once. Away from ties and faces the
derivative of the threshold average is the sum of the marginals times the derivatives of the
activation weights. Each such derivative is bounded by a constant times the grid norm of the
velocity. Inserting the weighted velocities into \eqref{eq:marginal} bounds the error at each
strike by $O(h\epsilon)$ times the maximum grid speed. The costs are constant in the
parameters for $|t|>H_0+3h$. Integrating this bound over the relevant strikes gives
\begin{equation}\label{eq:int5}
 \big|\partial_V F-\sum_z\partial_{\omega_z}F_z\big|
       \ll h(H_0+h)\epsilon\max_e\|\omega_e\|_{\mathrm{gr}}.
\end{equation}
Here \(V_y=\sum_{e:y(e)=y}f_e\omega_e\) on the first sink side, with matched parameters.

For completeness, after integrating the differences, the threshold average for a fixed grid
and fixed rows is continuous and convex along a line while all simplices stay fixed. Indeed
each strike cost is the submodular extension in the activation probabilities with the
whole-cell joins first. The probabilities are affine inside the simplices, and threshold
crossing switches the selected effective face with no jump in the average. By \eqref{eq:int4}
its separate Lipschitz bound in direction \(v_e\) is \(O(h^2 l_e\|v_e\|_{\mathrm{gr}})\). At
simplex crossings freeze the crossing edge at the crossing point. The frozen cost is convex
there, so the downward derivative jump is bounded by twice this Lipschitz bound. Uniform grid
translation gives \(O(\|v_e\|_{\mathrm{gr}})\) expected crossings per edge on a unit segment
by projecting the finite list of faces along the direction. Distinct vertices have
independent translations. The null events of ties or boundary positions for a fixed parameter
do not affect the derivative, by dominated convergence on the finite diagram. Thus
\begin{equation}\label{eq:int6}
 F_z(\zeta+v)\ge F_z(\zeta)+\partial_vF_z(\zeta)
                    -C h^2\sum_e l_e\|v_e\|_{\mathrm{gr}}^2.
\end{equation}
This argument takes derivatives of the integrated cost, preserving convexity. Subtracting a
separate parameter-dependent first-moment correction inside the convexity argument would
require an additional justification.

For $\gamma\in\cO_E$ the displacement vector with entries $\gamma c_{p(e)}$ at a sink $z$ is
an exact period. Indeed at $z$ one has $R(h_z)v=R(h_z)o+c_pm_y$ modulo $\lambda^M$. Upon
shifting $J$ by $\gamma c_p$, replace the row by $L_y-\gamma R(h_z)$ and precompose the
original observation by subtracting $\gamma R(h_z)v$ from the long word. These give identical
observations. Translation preserves the uniform row and grid laws, and this simultaneous
permutation fixes \(Z\), hence \eqref{eq:int3} commutes with that permutation, and the face
rule commutes as well. Denote the period by $v$ and keep only the entries on an arbitrary set
\(G\) of edges, calling the restricted vector \(v_G\). Apply \eqref{eq:int6} at both signs,
compare the endpoint values to the exact period translates by \eqref{eq:int4}, and conclude
\begin{equation}\label{eq:int7}
  |\partial_{v_G}F_z|\ll h^2
       \bigg(\sum_{e\in G} l_e\|v_e\|_{\mathrm{gr}}^2
                   +\sum_{e\notin G} l_e\bigg).
\end{equation}
Both coefficients here are independent of the total precision.

\subsection{Returning to variance}

For every fixed parameter, the random effective flags at a source have mean trace independent
of the parameter on their individual output. Translating the integral grids by the parameter
leaves the fractional position uniform and the corner differences fixed, with a common
rounded origin. Subtracting that origin times the omitted word from the long word gives the
same permutation for all involved corners at this vertex and preserves \(Z\). This proves
trace independence for the clipped joins. Pullback at a source side changes the traces
relative to the output sums by \(O((H_0+h)\epsilon)\) since the injective maps have that
cokernel bound before multiplication by height.

By \eqref{eq:int2}, if the expected variances of the random full source laws at parameters
\(V\) and 0 are \(D'(V),D'(0)\), then
\begin{equation}\label{eq:int8}
     D'(V)-D'(0)=2(F(V)-F(0))+O(h(H_0+h)\epsilon).
\end{equation}
Thus integration of \eqref{eq:int5} and \eqref{eq:int7} controls variance. The root of each
expected variance is within \(O(1)\) of the corresponding deterministic root variance by the
endpoint comparison above and the metric triangle inequality followed by the ordinary root
mean square inequality. The constant is independent of sufficiently large \(b\) under a fixed
bound on endpoint error. Consequently the positive gap of order \(b\) in
Proposition~\ref{prop:gap} gives
a positive lower bound on \(F(V)-F(0)\) of order \(b\) for all sufficiently large fixed
\(b\), all sufficiently large precisions thereafter, and matching endpoint velocities.

\section{From the variance gap to the cutoff bound}\label{sec:apply}

\begin{proof}[Proof of Proposition~\ref{prop:cutoff}]
Work in the range \eqref{eq:normalize}. Take the fixed parameters of
Section~\ref{sec:diagram}. In the distinguished component use for $P_0$ the Taylor polynomial
through degree $k-1$ at zero of
\[
        e^{-wt}S(-t)/S(0),\qquad t=-\log(1+dW_y)
\]
as a function of $W_y$. At all other embeddings take $P_0=1$. The constant term is one, the
coefficients are bounded uniformly and the remainder is $O_k(d^k)$ by \eqref{eq:normalize}.

Write \(G=\{B_p\le T\}\). At the first sinks, provide only the chosen archimedean component
of each velocity, setting the others to zero,
\[
 \omega_e=\Pi_D\,c_p\,\one_{G}(p)
     \frac{e^{-wt_z}(W\omega_x)(t_z-x)}
          {\lambda_0 b_z S(0)} .
\]
Take zero velocity on the auxiliary side. The coefficient $c_p$ includes $\lambda_0$ as in
\eqref{eq:trace}. On averaging at one retained source $y$ with the edge weights \(f_e\), the
factors \(b_z\) cancel, since the Frobenius masses over a prime add to one. As \(t_z=t_y+\log
p+O(X^{-K_1})\), the source displacement $V_y=\sum_{e:y(e)=y} f_e\omega_e$ divided by
\(\Pi_D\) is \(e^{-w t_y} S(-t_y)/S(0)\) up to \(O(X^{-K_1}/L_T(x))\). This error follows by
derivative domination, bounds on the cutoff, and the uniform local masses in
Section~\ref{sec:kernel}. Thus its distance from the target polynomial in grid units is
bounded independently of \(b\) for \(X\) large after \(b\), since \(q^{b}d^k=o_{b}(1)\). At
the other embeddings \(R_i=1\) and their prescribed values are bounded. On edgeless vertices
the comparison costs $O((H_0+b)^2\epsilon_X)$ in squared distance by their total mass.

The maximum velocity in grid units is \(O_{b}(nT/L_T(x))\). Therefore the whole-graph
derivative comparison costs at most
\[
                O_{b}(n^{C_2}X^{-7/16}T/L_T(x))=o(1)
\]
in our range, uniformly over the deformation. For each sink separately use integral periods
\(\gamma c_p\) with \(\gamma=\beta_z \xi\) for a fixed integral basis \(\xi\). Choose
\(\beta_z\) by the principal ideal and unit construction of \cite[\S4]{VII} to have size
comparable to \(X^{t_0}e^{-wt_z}/T\) at the chosen place, and comparable to one at every
other place. The prescribed sizes are at least one for large \(X\). The norms of these period
entries in grid units are
\[
        O_{b}((1+B_p)/T+X^{-8}).
\]
The exponent \(t_0\) in Section~\ref{sec:diagram} ensures the last error. Division of the
desired scalar by \(\beta_z\) and expansion in the real basis express the local velocity as a
real linear combination of the periods truncated to \(G\), with coefficients bounded by
\[
             O\left(\frac{T W(t_z-x)}{b_z L_T(x)}\right).
\]
This works also for a complex embedding, using both real axes simultaneously. Choosing the
generator at the sink time accommodates primes across the entire logarithmic interval.

Apply \eqref{eq:int7} and sum over sinks. The normalized edge lengths include \(b_z\). After
cancellation, the total mass over a prime is at most a fixed constant times \(W(\log
p-x)\mu_p\), since \(|t_y|\le1/2\) and \(W\) is comparable at bounded displacements. This
cancellation prevents loss of the length of the observation interval. The derivative
estimate, integrated along the unit segment, becomes
\[
   |F(V)-F(0)|\ \le\ o(1)+
     \frac{C_{b}}{L_T(x)}
         \left(\int_{a\le T}(1+a)^2/T\,dP_x(a)+T P_x((T,\infty))\right).
\]
Here \(F\) is the integrated expected cost of Section~\ref{sec:transport} and \(V\) the
source velocity vector. On the other hand \eqref{eq:gap} and \eqref{eq:int8} give
\(|F(V)-F(0)|\gg b\) once \(b\) is sufficiently large. The change of root variance at either
endpoint is \(O(1)\) independent of \(b\). Displacements across the integral grid leave
expected traces unchanged on the outputs. Choose this single \(b\) once. Rearranging gives
\eqref{eq:cutoff}.
\end{proof}

This proves the uniform estimate used in Section~\ref{sec:cutoff}. In particular, the
constant in \eqref{eq:logcut} is independent of $X$. Theorems~\ref{thm:irred}
and~\ref{thm:moment} follow. We turn to the application to pairs of cuspidal representations.

\section{A mean estimate for an integral coefficient}\label{sec:mean}

For the mixed product we need a second consequence of the prime diagrams. We now allow a
general integral coefficient $c$ satisfying the cyclotomic exclusion of
Section~\ref{sec:arithmetic}, and work in a single distinguished archimedean embedding. The
saving in the next proposition depends only on a moment exponent.

\begin{prop}\label{prop:mean}
Let $a\ge0$ and $1<u<\infty$. Let the good values of $c$ satisfy, for each fixed $0<c_1<c_2$
and $\xi>0$,
\[
        \sum_{c_1X\le p\le c_2X}\mu_p |c_p|^u\ll_{\xi,c_1,c_2} X^{ua+\xi}.
\]
For any compact interval $I$ and any $0<\gamma<(1-1/u)/2$ there is a finite $k$ such that
\begin{equation}\label{eq:smooth}
 \left|\sum_p\mu_p c_p p^{-a} f(\log(p/X))\right|
           \ll_{c,\gamma,I} X^{-\gamma}\|f\|_{C^k},
                        \qquad f\in C_c^\infty(I).
\end{equation}
\end{prop}

\begin{proof}
Use the one-row case of the allocation and transport argument of \cite[\S\S4--8]{VII}. We
describe the parameter choices and the change to the derivative estimate. Here the number of
omitted digits grows proportionally to $n=\log_qX$. Divide digit scores by $\sqrt n$ in the
units of Section~\ref{sec:layers} and use a large fixed clipping height $h$. Let $r$ denote
the translation rank, $\alpha_j$ the pointwise exponents, $d_j$ the archimedean degrees and
$A=\sum d_j\alpha_j$. Choose $0<\sigma<1$ first and then $\lambda',\theta',\xi>0$ so that
\begin{equation}\label{eq:choices}
 r(\lambda'A+[E:\Q]\theta')<\sigma,\qquad
 \gamma+\sigma/d_*+\xi/u<(1-\lambda')(1-1/u)/2 .
\end{equation}
Take source width $d_0=X^{-\lambda'}$, omitted length $b_0=\sigma n+O(1)$ through principal
lengths, and $k\lambda'>4+\alpha_*$. The pointwise bounds are retained at every place for the
word precisions and the changes of variables. The first inequality in \eqref{eq:choices} is
the positive-gap condition of \cite[\S7]{VII} for one active row. In that construction the
near primes have size $n^{10}/d_0$ up to fixed factors, so
$|c_p|_j=o(X^{\lambda'\alpha_j+\theta'})$ there. The margin in the digit count is fixed after
the coefficient has been chosen.

Suppose \eqref{eq:smooth} fails along a sequence with $\|f\|_{C^k}\le1$. Use the test
$\psi(t)=e^{-at} f(t)$, multiplied by a fixed constant to have norm at most one. For a real
place split into real and imaginary tests. The translated sum
\[
  \sum_p \mu_p c_p\,\psi\big(\log(p/X)-\log(1+d_0 W)\big)
\]
has value of size $\gg X^{a-\gamma}$ at $W=0$. Its largest Taylor coefficient through degree
$k-1$ has modulus $S\gg X^{a-\gamma}$. Divide by that coefficient and put the resulting
polynomial in its pivot row, using monomials elsewhere. The coefficients and the inverse of
the coefficient matrix are bounded because the pivot is one. For mesh exponent
$K=8+\max_j\alpha_j$ the relative sampling and Taylor errors of \cite[\S4]{VII} are
\[
 O(X^{\alpha_*+3/2-K-a+\gamma}),\qquad
 O(X^{\alpha_*-k\lambda'-a+\gamma}).
\]
Both are $o(X^{-2})$. Choose fixed sink intervals covering the translated support and
constant probability densities. The test divided by its pivot phase and the sink density is
bounded.

For a given realization of the smoothed observations in \cite[\S8]{VII}, let $m_y,m_e$ denote
the source and edge marginals of a cost at one level, and $D_e=|m_e-f_em_{y(e)}|$. The
distribution estimate there and the individual bound on a marginal give
\[
 \sum_eD_e\ll_h\epsilon,\qquad D_e\ll_h\mu_{y(e)}f_e/N,\qquad
                   \epsilon=n^3/\sqrt{Xd_0}.
\]
Here $N$ is the number of source sides of this diagram. The second bound follows also by
charging the entire length of the new output in the quotient integral. By \eqref{eq:edges}
the total first-side weight at a source over $p$ is $O(\mu_p)$. H\"older's inequality now gives
\begin{equation}\label{eq:holder}
 \sum_e D_e|c_{p(e)}|\le
 (\textstyle\sum_e D_e)^{1-1/u}
 (\textstyle\sum_e D_e|c_{p(e)}|^u)^{1/u}
       \ll_{h,\xi}\epsilon^{1-1/u}X^{a+\xi/u}.
\end{equation}
This bound holds throughout the motion, including every choice of the period shifts.

In the displacement norm of \cite[\S8]{VII} the velocity at edge $e$ is bounded by
$O(q^{b_0/d_*}|c_{p(e)}|/S)$. The derivative of its activation weight is bounded by $O(n)$
times this norm. The source velocity is the $f_e$-weighted sum over incident edges. Thus
before taking absolute values the derivative difference is a sum of activation derivatives
multiplied by $m_e-f_em_{y(e)}$, up to an overall sign. By \eqref{eq:holder} its absolute
value is at most
\[
    O_{h,\xi}\left(nq^{b_0/d_*}S^{-1}
                       \epsilon^{1-1/u} X^{a+\xi/u}\right)=o(1)
\]
by the second inequality of \eqref{eq:choices}. The local derivatives average to zero over
the full periods from \cite[Lemma~8.6 and the completion of transport]{VII}. For
each first-side sink time cell $I$ and each integral basis vector $\xi$, choose an
independent phase $s_{I,\xi}$ uniform on $[0,1]$. Use one phase for all colors in that
cell. At $y$ add $\sum_{I,\xi}s_{I,\xi}\xi c_{p(y,I)}$, summing over cells it meets.
Separation of prime logarithms makes $p(y,I)$ unique. Each incident vector at a sink
therefore runs through a full period when the corresponding phase varies. The integral
of the derivative in that direction is the difference of the equal endpoint costs.
The actual velocity is a real linear combination of these period directions since the
integral basis spans $E_\R$. The phase displacement is $O(X^{1+\alpha_j})$ at each
place $j$. With translation scale $X^{8+\max_j\alpha_j}$ and representative sizes
$O(X)$ its grid norm is $O(X^{-6})$, which preserves the endpoint estimates. Integrating over
the unit path and the fixed clipping interval
gives an $o(1)$ change in energy. This contradicts the positive near gap and the comparison
of the two diagrams in \cite[\S7]{VII} for sufficiently large fixed $h$.
\end{proof}

The rank $r$ can grow with the coefficient, as can $k$ and the implicit constant in
\eqref{eq:smooth}. The permissible range for $\gamma$ is unchanged.

\section{A common zero-free region for finite Galois twists}\label{sec:end}

\subsection{Statements of the applications}

Fix a totally real or CM field $F$. For $i=1,2$ let $P_i$ be a regular algebraic cuspidal
representation of $\GL_{n_i}(\A_F)$, and let $\pi_i$ be its unitary normalization. Write
$A_{i,v}$ for the unramified Satake matrix of $\pi_i$ at a good finite place $v$ and put
$q_v=Nv$. For a continuous complex representation $\tau$ of $G_F=\Gal(\overline F/F)$ with
finite image, consider
\begin{equation}\label{eq:euler}
 L_\tau^S(s)=\prod_{v\notin S}
 \det\!\left(1-q_v^{-s} A_{1,v}\otimes A_{2,v}^{-\tp}
                         \otimes\tau(\Frob_v)\right)^{-1}.
\end{equation}
Frobenius is arithmetic. The finite set $S$ contains the exceptions for the two systems and
the ramification of $\tau$. We also omit the places above the chosen coefficient prime when
using the Galois realizations.

\begin{theorem}[Finite Galois twists]\label{thm:pair}
There is an $\eta>0$ depending only on $F,\pi_1,\pi_2$ such that, for every finite-image
$\tau$, the Euler product \eqref{eq:euler} continues meromorphically from $\Re s>1$ and satisfies
\begin{equation}\label{eq:main}
 L^S(s,\pi_1\times\pi_2^\vee\otimes\tau)
           =\zeta_F^S(s)^{m_\tau}\exp H_\tau^S(s),
                \qquad \Re s>1-\eta,
\end{equation}
where $H_\tau^S$ is holomorphic. The function has no zeros there and its pole order at $1$ is
$m_\tau$. The width is independent of the dimension, conductor and image of $\tau$, including
nonsolvable images.
\end{theorem}

To specify the multiplicity, fix a rational prime $\ell$ and an identification
$\overline{\Q}_\ell\simeq\C$. Let $V_i$ be the dual of the semisimple Galois representation
attached to $P_i$ in geometric Frobenius conventions. At a good place the arithmetic
eigenvalues on $V_i$ are those of $q_v^{w_i/2}A_{i,v}$, where $w_i$ is an integer. Write
$\chi$ for the cyclotomic character and $d=(w_1-w_2)/2$. Then
\begin{equation}\label{eq:hom}
 m_\tau=
 \begin{cases}
 \dim_{\overline{\Q}_\ell}\Hom_{G_F}
      (V_2\otimes\chi^d,V_1\otimes\tau_\ell),&d\in\Z,\\
 0,&d\notin\Z .
 \end{cases}
\end{equation}
In particular, the parity obstruction uses the two arithmetic weights. The pole order makes
this formula independent of the auxiliary realization.

\begin{theorem}[Finite extensions]\label{thm:ext}
The same $\eta$ works simultaneously for all finite extensions $K/F$ and all finite-image
representations $\rho$ of $G_K$. At $w\mid v$ the Satake matrices in the Euler product over
$K$ are $A_{i,v}^{f(w/v)}$, with $f(w/v)$ the residue degree. The zeta factor is $\zeta_K^S$
and the multiplicity is \eqref{eq:hom} for the restricted Galois representations and $\rho_\ell$.
\end{theorem}

Theorem~\ref{thm:ext} concerns the specified Euler data. It applies to fields of mixed
signature and to extensions with nonsolvable normal closure. The estimates used to construct
the holomorphic logarithm have constants and differentiability orders that can depend on the
individual representation.

\subsection{The Galois multiplicity for a pair}

Realize $\tau$ over an enlarged number field. With $d=(w_1-w_2)/2$ as in \eqref{eq:hom},
choose an integer $j\ge0$ so that
\[
             R=(V_1\otimes V_2^\vee\otimes\tau_\ell)\otimes\chi^j
\]
has integral roots and $a=j+d\ge1$. The reductivity argument applied to the direct sum and
the same induction calculation give semisimplicity and the required bounds over $\Q$.

If $\chi^e$ occurs in this induction there is a nonzero map $V_2\chi^{e-j}\to
V_1\otimes\tau_\ell$. Over the field $K$ fixed by $\ker\tau$, the restrictions of
$V_2\chi^{e-j}$ and $V_1$ have a common irreducible constituent. By Theorem~\ref{thm:irred}
and Clifford theory their distinct constituents each form a single conjugacy orbit, hence the
same orbit, with constant multiplicity in each restriction. It follows that
\[
       (\det V_1)^{n_2}|_{G_K}
             =(\det(V_2\chi^{e-j}))^{n_1}|_{G_K}.
\]
The determinants of the unitary Satake matrices have modulus one. Comparing moduli at a good
place of $K$ gives $e=j+d=a$, also when $K$ has mixed signature. Thus the multiplicity is
zero for nonintegral $d$ and otherwise equals \eqref{eq:hom} by reciprocity.

After removal of those constituents the remaining trace is an integral coefficient with the
cyclotomic exclusion. In the chosen embedding its value is
\begin{equation}\label{eq:mixed}
 c_p=p^a\left(
   \sum_{q_v=p}\tr A_{1,v}\,\overline{\tr A_{2,v}}\,
                  \tr\tau(\Frob_v)-m_\tau\right).
\end{equation}
A half-integral $a$ here describes the complex normalization. The Galois construction uses
the integral twist $j$.

\subsection{Continuation of the twisted products}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Use $u=1+\min(\eps_1,\eps_2)$ from Theorem~\ref{thm:moment}. Cauchy--Schwarz over $v$ bounds
the uncentered sum in \eqref{eq:mixed} by $\dim(\tau)\sqrt{B_{1,p}B_{2,p}}$. Another
application over $p$, using \eqref{eq:moment}, gives
\[
                   \sum_{p\asymp X}\mu_p |c_p|^u\ll_\tau X^{au}.
\]
Proposition~\ref{prop:mean} now gives \eqref{eq:smooth} for every $0<\gamma<(1-1/u)/2$, with
this same range for every twist. The zero coefficient satisfies the estimate directly.

Initially omit all places over a finite set of rational primes containing the exceptions. The
Euler logarithm of \eqref{eq:euler} converges absolutely for $\Re s>1$ by the two positive
self-products and Cauchy--Schwarz. On the residual pairs, the negative logarithmic derivative
converges absolutely for $\Re s>1-\min(\beta_1,\beta_2)$ by \eqref{eq:residual} and
$|\tr(\tau(\Frob_v)^k)|\le\dim\tau$, where the trace is taken after powering.

Subtract $m_\tau$ copies of the negative logarithmic derivative of rational zeta with the
same omissions. Its higher powers converge absolutely for $\Re s>1/2$. For the remaining
difference choose $f\in C_c^\infty(\R)$ with $\sum_{l\in\Z}f(t-l)=1$. At center $l$ use
\eqref{eq:smooth} with $X=e^l$ and test $f(t)e^{-(s-1)t}$. The external factor is
$e^{-(s-1)l}$. On compact subsets of $\Re s>1-\gamma$ the differentiated test norms are
bounded and the bounds for the resulting sums are summable in $l$. This gives normal
convergence and a holomorphic continuation of the derivative difference. Integrate its
negative from $2$, with initial value given by the Euler logarithm of the ratio. The
half-plane is simply connected, so exponentiation gives the desired factorization with
rational zeta.

For clarity, the zeta assertion used here is the weight-zero case of \cite[Theorem~9.2]{VII}.
Applied to the trivial representation it gives nonvanishing of rational zeta for $\Re s>1/2$
and its simple pole at one. Applied to the permutation representation on embeddings of $F$
with the single trivial constituent removed, it gives a holomorphic logarithm of
$\zeta_F^S/\zeta_\Q^S$ there. The polynomials in both applications are integral with roots of
modulus one. This replaces rational zeta by $\zeta_F^S$.

Finally fix any
\begin{equation}\label{eq:width}
 0<\eta<\min\left\{\beta_1,\beta_2,\frac{1-1/u}{2},
                          1-\vartheta_{n_1}-\vartheta_{n_2}\right\}.
\end{equation}
Take $\gamma>\eta$ in the permitted range. At any good place restored individually, the
eigenvalues of the local tensor have modulus at most $q_v^{\vartheta_{n_1}+\vartheta_{n_2}}$
by \eqref{eq:lrs}. Its factor and reciprocal admit holomorphic logarithms in the indicated
half-plane, as do the omitted zeta factors. This proves \eqref{eq:main} for the specified
$S$, with precisely the pole order \eqref{eq:hom}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ext}]
Use $\tau=\Ind_{G_K}^{G_F}\rho$ in Theorem~\ref{thm:pair}. Each Frobenius cycle of length
$f=f(w/v)$ permutes $f$ blocks. The product around the cycle acts by the $f$th powers of the
Satake matrices and by $\rho(\Frob_w)$. The block determinant is the corresponding
determinant in the $f$th power of the Euler variable. This proves equality of the incomplete
products. Frobenius reciprocity identifies the multiplicities because tensoring commutes with
induction after restriction of the other factor. The weight-zero argument for $K$ replaces
the zeta factor, and the same local bounds apply to powered roots relative to $q_w=q_v^f$.
Thus \eqref{eq:width} works unchanged.
\end{proof}

In particular, for a restricted self-product the order of the pole is the endomorphism
dimension of the restricted representation. The proof uses the powered unramified data
throughout and requires no construction of an automorphic representation over $K$.

\subsection{The standard function}

\begin{cor}\label{cor:standard}
For a single input with unitary normalization $\pi$ of rank greater than one, let
$0<\delta<\min(\eps,\beta)$ in
Theorem~\ref{thm:moment}. The incomplete standard function of $\pi$ with any finite-image
twist is holomorphic and nonvanishing in
\[
                       \Re s>\frac12+\frac{1}{4(1+\delta)}.
\]
The same assertion holds for the powered Euler data over every finite extension. For the
untwisted completed standard function every zero satisfies
\[
                      |\Re s-1/2|\le\frac{1}{4(1+\delta)} .
\]
\end{cor}

\begin{proof}[Proof of Corollary~\ref{cor:standard}]
Repeat the coefficient argument with \(V_2\) trivial. There is no cyclotomic power after
twisting by a finite image. Otherwise on its kernel there is a cyclotomic line in \(V_1\),
and irreducibility by Theorem~\ref{thm:irred} makes \(V_1\) a cyclotomic twist of a
finite-image representation,
contrary to distinct labelled Hodge--Tate numbers. The moment exponent can be taken to be
\(2(1+\epsilon_1)\) by Cauchy--Schwarz over the bounded number of places
above a prime. Proposition~\ref{prop:mean} therefore permits every saving smaller than
$1/2-1/(4(1+\eps_1))$. At the residual powers apply
\[
 \sum_{\rm res} |\operatorname{tr} A_v^k|\log q_v\,q_v^{-k\sigma}
 \le \left(\sum_{\rm res}|\operatorname{tr} A_v^k|^2\log q_v\,
                   q_v^{-k(1-\beta_1)}\right)^{1/2}
      \left(\sum_{\rm res} \log q_v\, q_v^{-k(2\sigma-1+\beta_1)}
                                                   \right)^{1/2}.
\]
The second sum converges for \(2\sigma-1+\beta_1>1/2\), since all the norms are rational
prime powers of exponent at least two, with at most \([F:\mathbb Q]\) terms per underlying
prime and exponent. Thus for any \(0<\delta<\min(\epsilon_1,\beta_1)\) the incomplete
standard function twisted by any finite-image label is holomorphic and nonzero for
\[
                        \Re s>\frac12+\frac{1}{4(1+\delta)} .
\]
The boundary is strictly below \(3/4\). The same statement applies to the powered data over
arbitrary finite extensions by the induction argument of Theorem~\ref{thm:ext}. For the
original untwisted completed standard function, the deleted local and gamma factors have
entire reciprocals, so cannot introduce any zeros. Applying the functional equation and the
same result to the dual puts every zero in
\[
               |\Re s-1/2|\le\frac{1}{4(1+\delta)} .
\]
The dual has the same absolute traces at every power by unitarity, so the same exponents apply.
\end{proof}


\begin{thebibliography}{10}

\bibitem{AHTW}
L.~A'Campo, B.~Hevesi, J.~A.~Thorne and D.~Whitmore,
\emph{Local-global compatibility of automorphic Galois representations over CM fields at $p$},
\href{https://arxiv.org/abs/2607.11763}{arXiv:2607.11763} (2026).

\bibitem{ACC}
P.~B.~Allen et al.,
\emph{Potential automorphy over CM fields},
\href{https://arxiv.org/abs/1812.09999}{arXiv:1812.09999}.
See also the \href{https://www.dpmms.cam.ac.uk/~jat58/Ramanujan.pdf}{authors' version}, Theorem~2.3.2.

\bibitem{AC}
J.~Arthur and L.~Clozel,
\emph{Simple Algebras, Base Change, and the Advanced Theory of the Trace Formula},
Annals of Mathematics Studies \textbf{120}, Princeton University Press, 1989.

\bibitem{BLGGT}
T.~Barnet-Lamb, T.~Gee, D.~Geraghty and R.~Taylor,
\emph{Potential automorphy and change of weight},
Ann. of Math. (2) \textbf{179} (2014), 501--609.
\href{https://arxiv.org/abs/1010.2561}{arXiv:1010.2561}.

\bibitem{BB}
V.~Blomer and F.~Brumley,
\emph{On the Ramanujan conjecture over number fields},
Ann. of Math. (2) \textbf{174} (2011), 581--605.
\href{https://arxiv.org/abs/1003.0559}{arXiv:1003.0559}.

\bibitem{BH}
G.~B\"ockle and C.-Y.~Hui,
\emph{Weak abelian direct summands and irreducibility of Galois representations},
\href{https://arxiv.org/abs/2404.08954v2}{arXiv:2404.08954v2} (2024).

\bibitem{Br}
F.~Brumley,
\href{https://webusers.imj-prg.fr/~farrell.brumley/Research_files/EffMult1.pdf}{\emph{Effective multiplicity one on $\GL_n$ and narrow zero-free regions for Rankin--Selberg $L$-functions}},
Amer. J. Math. \textbf{128} (2006), 1455--1474.

\bibitem{Clozel}
L.~Clozel,
\emph{Motifs et formes automorphes. Applications du principe de fonctorialit\'e},
in \emph{Automorphic Forms, Shimura Varieties, and $L$-Functions}, Vol.~I, Perspectives in
Mathematics \textbf{10}, Academic Press, 1990, 77--159.

\bibitem{Cog}
J.~W.~Cogdell,
\href{https://people.math.osu.edu/cogdell.1/fields-www.pdf}{\emph{Lectures on $L$-functions, converse theorems, and functoriality for $\GL_n$}},
Fields Institute Monographs \textbf{20}, American Mathematical Society, 2004, 1--96.

\bibitem{FW}
Z.~Feng and D.~Whitmore,
\emph{Irreducibility of polarized automorphic Galois representations in infinitely many dimensions},
\href{https://arxiv.org/abs/2507.22631v2}{arXiv:2507.22631v2} (2025).

\bibitem{II}
OpenAI,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-II-Comparison-to-Galois-cohomology-December-25-2026/build/main.tex}{\emph{Synthetic arithmetic cohomology II. Comparison to Galois cohomology}},
preprint, 25 December 2026, revision \texttt{0364b3e}.

\bibitem{VII}
OpenAI,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/build/main.tex}{\emph{The Birch and Swinnerton-Dyer conjecture for abelian varieties over number fields}},
preprint, 25 December 2026, revision \texttt{0364b3e}.

\bibitem{Sh}
A.~Shavali,
\emph{Irreducibility and monodromy of automorphic Galois representations of $\GL(4)$},
\href{https://arxiv.org/abs/2603.19768}{arXiv:2603.19768} (2026).

\end{thebibliography}
\end{document}